\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=24mm,bottom=24mm,footskip=13mm]{geometry}
\usepackage{microtype,booktabs,needspace,xcolor,fancyvrb}
\usepackage[unicode,colorlinks,linktoc=all]{hyperref}
\definecolor{ink}{HTML}{174E66}
\hypersetup{linkcolor=ink,urlcolor=ink,citecolor=ink,
 pdftitle={Stability of KL choice and finite-design estimation of information costs under a three-point mean constraint},pdfauthor={Etsuo Kato},
 pdfsubject={Information theory and inverse optimization},
 pdfkeywords={inverse optimization, relative entropy, revealed preference, stability, experimental design}}
\newcommand{\statement}[1]{\par\addvspace{7pt}\Needspace{4\baselineskip}\noindent\textbf{#1}}
\newcommand{\lead}[1]{\par\addvspace{3pt}\noindent\textit{#1}}
\newcommand{\backsection}[2]{\Needspace{6\baselineskip}\pdfbookmark[1]{#1}{#2}\section*{#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries Stability of KL choice and finite-design estimation of information costs under a three-point mean constraint\par}
\vspace{9pt}
{\large Etsuo Kato\par}
\vspace{3pt}
{\small 29 December 2026\par}
\end{center}
\pdfbookmark[1]{Abstract}{abs}
\begin{abstract}

We compare choices generated by a convex information cost and a fixed linear reward with those generated by relative entropy on a three-point mean constraint. Under bounded log-scale curvature, uniform log-odds discrepancy over all positive reference laws controls the cost derivative and reward contrast up to a common scale. For ordinary KL projections we obtain the sharp contrast coefficient.

When the unadjusted reference mean is below the target $m$, stability uniform in the endpoint cutoff holds exactly for generating contrasts $\kappa\ge\lambda\log(1-m/b)$, where $b$ is the upper site and $\lambda$ is the left mass share along the feasible direction. Below this threshold and for $m>0$, we determine the exact cutoff at which identification returns, both for cutoffs on rewarded choices and for cutoffs on ordinary KL projections. Linear stability holds even at the critical cutoff. For $m=0$ and $\kappa<0$, the optimal simultaneous stability constant grows as $1/T$ as the cutoff $T$ tends to zero.

Finite designs admit smooth observationally equivalent costs. For a normalized monotone spline fit we bound the estimation error using approximation error, response error and a restricted singular value. Simulations illustrate finite-sample bias and poor conditioning even when every spline column is observed.

\par\smallskip\noindent\textbf{Keywords.} inverse optimization, relative entropy, revealed preference, stability, experimental design.\end{abstract}

\section{Choice model and related work}

Let $s=(-a,0,b)$ with $a,b>0$, $0\le m<b$, $\lambda=b/(a+b)$, $\rho=1-\lambda$, $r=m/b$ and $d=1-r$. All positive laws of mean $m$ have the form
\[
q(t)=(\lambda t,d-t,r+\rho t),\qquad 0<t<d,\qquad v=q'(t)=(\lambda,-1,\rho).
\]
For positive probability vectors write $D_f(w\Vert p)=\sum_i p_i f(w_i/p_i)$ and use $f(u)=u\log u$ for $D_{\rm KL}$. Assume $f(1)=0$, $f\in C^2(0,\infty)$ and $0\le uf''(u)\le H<\infty$. For a positive reference law $p$ let
\begin{equation}
F_p(t)=D_f(q(t)\Vert p),\qquad
\widehat t(p)\in\arg\min_{0<t<d}\{F_p(t)-Kt\}. \label{eq:1}
\end{equation}
With fixed reward vector $R$, $K=v^\top R$ is the only contrast affecting choice. Adding a multiple of $\mathbf 1$ or $s$ to $R$ has no effect. Positive common scaling of $(f,K)$ also preserves choices, as does adding $A(u-1)$ to $f$. Bounds involving $H$ use the chosen cost units.

Write $A_p(t)=D_{\rm KL}(q(t)\Vert p)$. Let $t_{\kappa}^*(p)$ minimize $A_p(t)-\kappa t$ and put $t_*=t_0^*$. The KL derivative increases strictly from $-\infty$ to $+\infty$, so these benchmarks are unique. We take $H>0$ throughout. Every counterexample with a larger curvature cap can be rescaled by multiplying the candidate cost and contrast by the same positive factor. For \eqref{eq:1} we assume an interior minimizer exists at each tested reference and select one if necessary. Define
\[
W(t)=t(d-t)/d,\qquad L(t)=\log(t/(d-t)),\qquad h(x)=f'(e^x)-f'(1).
\]
Here $L'=1/W$, $h(0)=0$ and $0\le h'\le H$. Section 2 compares exact choices across models. Sections 3--5 treat measurement error in a finite collection of choices.

The objective belongs to the perturbed-utility framework \cite{FIS}. In rational inattention, revealed preference restricts information acquisition costs \cite{CD}, and behavioral axioms characterize Shannon and related costs \cite{CDL}. Dewan and Neligh \cite{DN} vary incentives to estimate information costs. Wang \cite{Wa} proposes sieve minimum-distance estimation from market shares in a rational inattention model with heterogeneous payoffs. Bloedel, Denti and Pomatto \cite{BDP} use divergences to price experiments. Here the decision variable is a single constrained action law, and the reference varies with the reward held fixed.

Our estimator specializes the optimality-residual approach of \cite{KWB,BGP} to a one-dimensional feasible set. Lin, Yin and Liu \cite{LYL} jointly estimate utility parameters and a perturbation using convex combinations of basis functions and a bilevel procedure. Here a spline represents the derivative in log coordinates, so estimation reduces to one constrained least-squares problem. Measurement error in inverse optimization raises robustness and consistency issues \cite{TB,ASS}. We study a deterministic perturbation bound and repeated sampling at fixed references. The companion paper \cite[Theorems 1 and 3]{I1} classifies exact rationalizations, including a total-variation ambiguity for some zero-contrast tests. Differentiability excludes that corner here. We use the stationarity theorem of \cite{H} for ordinary projections and give a separate quantitative argument for rewarded choices. The shifted weighted Jensen inequality below is related to restricted-domain stability \cite[Section 3]{JMS}. Our admissible arguments are coupled by probability normalization.

\section{Uniform comparisons with KL choices}

Differentiation with $u_i=q_i(t)/p_i$ gives
\begin{equation}
0\le F_p''(t)=\sum_i\frac{v_i^2}{q_i(t)}u_i f''(u_i)
\le H\left(\frac{\lambda}{t}+\frac1{d-t}+\frac{\rho^2}{r+\rho t}\right)
\le H L'(t). \label{eq:2}
\end{equation}
Thus $|F_p'(t)-K|\le H|L(t)-L(\widehat t)|$. For later use, if $\sup_x|h(x)-cx|\le E$ for some $c\ge0$, integration from $1$ to $u$ with $A=f'(1)-c$ gives
\begin{equation}
\begin{aligned}
|f(u)-cu\log u-A(u-1)|&\le E|u-1|,\quad u>0,\\
|D_f(w\Vert p)-cD_{\rm KL}(w\Vert p)|&\le E\|w-p\|_1.
\end{aligned}\label{eq:3}
\end{equation}
The second inequality holds on every finite alphabet for positive laws, since the affine term sums to zero.

\subsection{Ordinary projections on a restricted set of references}

Fix $0<T\le d$ and let $\mathcal P_T$ consist of positive $p$ with $p\cdot s<m$ and $t_*(p)<T$. By \cite[Lemma 2 and Theorem 5]{H}, for a finite convex $C^1$ generator with $f(1)=0$, the hypothesis $|F_p'(t_*)|\le\eta$ throughout $\mathcal P_T$ gives $\sup_x|h(x)-cx|\le C_m\eta$ for some $c\ge0$, hence \eqref{eq:3}. The constants below are independent of $T$:
\[
C_m=\begin{cases}\max\{2,(1+2\rho)/\lambda\},&m=0,\\
(3+2\rho)/\lambda,&m>0,
\end{cases}
\qquad
\gamma_m=\begin{cases}1,&m=0,\\ \lambda,&m>0.\end{cases}
\]

\statement{Theorem 1.} Suppose every $p\in\mathcal P_T$ has a selected interior optimum in \eqref{eq:1} satisfying $|L(\widehat t)-L(t_*)|\le\xi$. Then
\begin{equation}
|K|\le\gamma_m H\xi,\qquad
E=C_m(H\xi+|K|)\le C_m(1+\gamma_m)H\xi \label{eq:4}
\end{equation}
is admissible in \eqref{eq:3} for some $c\ge0$. In particular $E=C_mH\xi$ suffices for $K=0$.

\lead{Proof.} By \eqref{eq:2}, $|F_p'(t_*)-K|\le H\xi$. Fix $0<t<T$ and take $p_i\propto q_i(t)e^{-\theta s_i}$ for $\theta>0$. The mean starts at $m$ and has derivative $-\operatorname{Var}_p(s)<0$. The KL derivative at $t$ vanishes since $v\cdot s=v\cdot\mathbf1=0$. Thus $t_*=t$ and $F_p'(t)\to0$ as $\theta\downarrow0$, giving $|K|\le H\xi$.

For $m>0$, let $t\downarrow0$ along these tests with $\theta\downarrow0$. All three log ratios at $t$ tend to zero. Also $\widehat t\to0$ and $|\log(\widehat t/t)|\le\xi$ because $\log t$ is 1-Lipschitz in $L$. In the middle bound of \eqref{eq:2} the last two terms stay bounded near zero. Integration therefore gives $|K-F_p'(t)|\le\lambda H\xi+o(1)$. Now apply the quoted result with $\eta=H\xi+|K|$. \hfill$\square$

\statement{Sharpness of the contrast bound.} For $f(u)=Hu\log u$, $H>0$, the middle bound in \eqref{eq:2} is attained. When $m=0$, $L(\widehat t)-L(t_*)=K/H$. When $m>0$, $WF_p''\ge H[\lambda(d-t)+t]/d\ge\lambda H$, and $WF_p''\to\lambda H$ at zero. Consequently the discrepancy is at most $|K|/(\lambda H)$ and approaches this value as $t_*\downarrow0$, by integrating in $L$. Thus $\gamma_m$ is optimal. We make no sharpness claim for the generator bound, which deteriorates as $\lambda\downarrow0$.

The discrepancy in Theorem 1 includes the effect of the reward even with perfect data. If a measured response is within $e_0$ of the exact response in log odds and within $\xi$ of the benchmark on every test, use $\xi+e_0$ in place of $\xi$.

\statement{Lemma 2 (relative error).} For any $t,t'\in(0,d)$, if $|t'-t|\le\delta W(t)$ with $0\le\delta<1$, then $|L(t')-L(t)|\le-\log(1-\delta)$. A common $\delta$ suffices for a uniform bound.

\lead{Proof.} Since $|W'|\le1$, integrate $1/W$ along the segment using $W(w)\ge W(t)-|w-t|$. \hfill$\square$

\subsection{A rewarded benchmark with all positive references}

\statement{Theorem 3.} Fix any $\kappa\in\mathbb R$. Suppose every positive $p$ has a selected interior optimum in \eqref{eq:1} with $|L(\widehat t)-L(t_{\kappa}^*)|\le\xi$. There exists $c\in[0,H]$ such that, for $\eta=H\xi$,
\begin{equation}
|K-c\kappa|\le3\eta,\qquad
\sup_{x\in\mathbb R}|h(x)-cx|\le\frac{6}{\lambda}\eta. \label{eq:5}
\end{equation}
The latter bound supplies $E$ in \eqref{eq:3}. The constants are uniform in $\kappa$. This comparison allows a large reward but uses a larger reference set than Theorem 1. Section 2.3 gives smaller sufficient sets.

\lead{Proof.} For $0<t<d$ and $\theta\in\mathbb R$ take
\[
p_i=q_i(t)\exp(-\theta s_i+\kappa\mathbf1_{\{i=2\}})/Z,\qquad
Z=\lambda t e^{a\theta}+(d-t)e^\kappa+(r+\rho t)e^{-b\theta}.
\]
The log ratios are $x=z+\kappa-a\theta$, $z=\log Z-\kappa$, $y=z+\kappa+b\theta$. Since $\lambda x+\rho y-z=\kappa$, this gives $t_{\kappa}^*=t$. By \eqref{eq:2},
\begin{equation}
|\lambda h(x)+\rho h(y)-h(z)-K|\le\eta. \label{eq:6}
\end{equation}
At fixed finite $\theta$ this inequality extends to $t=0,d$ by continuity of the displayed arguments. These endpoint evaluations are limits of tests.

\lead{Control on a half-line.} We adapt the comparison at a common first argument in \cite[Lemma 2]{H}. Write $\ell=\log d$. For fixed $z>\ell$ and sufficiently large $\theta$, the target $Z=e^{z+\kappa}$ lies strictly between $Z(0,\theta)\to de^\kappa$ and $Z(d,\theta)\to\infty$. For any $z,z_0>\ell$ prescribe the same sufficiently negative $x$ in both tests by taking $\theta=(z+\kappa-x)/a$ and its counterpart at $z_0$. Subtraction gives
\[
|\rho[h(u+(z-z_0)/\rho)-h(u)]-h(z)+h(z_0)|\le2\eta
\]
for all sufficiently large $u=(z_0+\kappa-\lambda x)/\rho$. Choose a single sequence $U_j\to\infty$ with $h(U_j)/U_j\to c\in[0,H]$. The sequence is common to every pair of arguments. For any fixed shift $\delta_0$ the average of $h(u+\delta_0)-h(u)$ over $[V,U_j]$ tends to $c\delta_0$ for any fixed lower limit $V$. Indeed the integral equals
$\int_{U_j}^{U_j+\delta_0}h-\int_{V}^{V+\delta_0}h$, and the first integral differs from $\delta_0h(U_j)$ by at most $H\delta_0^2/2$. Averaging above the threshold for each pair proves
$|g(z)-g(z_0)|\le2\eta$ for $g(u)=h(u)-cu$. Extend to $[\ell,\infty)$ by continuity. Since $\ell\le0$ and $g(0)=0$, $|g|\le2\eta$ there.

\lead{Contrast.} Replace $h,K$ by $g,K-c\kappa$ in \eqref{eq:6}. For $\kappa\ge0$ take $t=0,\theta=0$, so that
\[
x=y=\log(de^\kappa+r)\ge0,\qquad z=\log(d+re^{-\kappa})\ge\ell.
\]
Here $g(z)$ need not vanish. Since $x=y$, the residual is $g(x)-g(z)-(K-c\kappa)$, and the half-line difference estimate gives $|g(x)-g(z)|\le2\eta$. For $\kappa<0$ take $t=d,\theta=0$, giving $(0,-\kappa,0)$. Both yield $|K-c\kappa|\le3\eta$.

\lead{Remaining arguments.} It suffices to realize each $x<0$ with $y,z\ge\ell$. For $\kappa\ge0$ use $t=0$ and increase $\theta$ from zero. Then $x$ goes continuously from $\log(de^\kappa+r)\ge0$ to $-\infty$, $z\ge\ell$ and $y=\log(de^{\kappa+b\theta}+r)\ge0$. For $\kappa<0$ first use $t=d$. Then $x$ goes from zero to $\log(\lambda d)$ as $\theta\to\infty$, $y=\log(\lambda d e^{(a+b)\theta}+r+\rho d)\ge0$, and $Z\ge d$ by $\lambda e^{a\theta}+\rho e^{-b\theta}\ge1$. This covers $\log(\lambda d)<x<0$. For $x<\log(\lambda d)$ fix a sufficiently large positive $\theta$ and vary $t$ from zero to $d$. The first argument at zero tends to $-\infty$ with $\theta$, and at $d$ it exceeds $\log(\lambda d)$. Throughout this segment $Z\ge de^\kappa$ by affinity in $t$ and the endpoint bounds, so $z\ge\ell$ and $y\ge0$ for large $\theta$. Continuity supplies the missing boundary value of $g$ from adjacent estimates. In all these tests $g(z)-\rho g(y)=\lambda g(z)+\rho[g(z)-g(y)]$, whose magnitude is at most $2\eta$ by the half-line estimates. Thus \eqref{eq:6} gives $\lambda|g(x)|\le\eta+3\eta+2\eta$, proving \eqref{eq:5}. \hfill$\square$

\statement{Scale and choice of benchmark.} Put $S=h(1)$. If $S>6\eta/\lambda$, then $c\ge S-6\eta/\lambda>0$ and
\[
|K/c-\kappa|\le 3\eta/(S-6\eta/\lambda).
\]
Without a positive scale bound, small absolute errors need not control the ratio. On a fixed reference set one can compare several benchmarks using the same choices. The proof selects $c$ from $h$ alone. On the full set, the generator bound therefore holds with the infimum of the uniform discrepancies over $\kappa$. The reward bound refers to the particular benchmark tested.

\subsection{Which references suffice?}

Fix $0<T\le d$. All sets below consist of positive reference laws. Write
\[
\begin{aligned}
\mathcal R_{\kappa,T}&=\{p:t_\kappa^*(p)<T\},\\
\mathcal Q_{\kappa,T}&=\{p\in\mathcal R_{\kappa,T}:p\cdot s<m\},\\
\mathcal P_T&=\mathcal Q_{0,T}.
\end{aligned}
\]
Throughout this section the comparison is with $t_\kappa^*$, even on $\mathcal P_T$, where the cutoff uses $t_*$. We ask whether the two bounds in \eqref{eq:5} hold with constants independent of $T$.

\statement{Changing the cutoff.} For every real $\kappa$ define
\[
G(t)=\lambda\log t-\log(d-t)+\rho\log(r+\rho t),\qquad
\tau(t)=G^{-1}(G(t)-\kappa).
\]
The function $G$ increases strictly from $-\infty$ to $+\infty$. Hence $\tau$ is an increasing bijection of $(0,d)$ onto itself, extended continuously by $\tau(0)=0$ and $\tau(d)=d$. Since
\[
A_p'(t)=G(t)+\lambda\log\lambda-\sum_i v_i\log p_i,
\]
subtracting the two stationarity equations gives, for every positive reference,
\begin{equation}
t_*(p)=\tau(t_\kappa^*(p)),\qquad
\mathcal P_{\tau(T)}=\mathcal Q_{\kappa,T}. \label{eq:7}
\end{equation}
In particular the change of cutoff does not depend on the reference.

\statement{Which mean is tested?} For generating contrast $\kappa$ (denoted $k$ in \cite{I1}), the \emph{upward tests} of \cite[Theorem 3]{I1} use $\widetilde p_i\propto p_i\exp(-\kappa\mathbf1_{\{i=2\}})$ and require both $\widetilde p\cdot s<m$ and $t_\kappa^*(p)<T$. In the parametrization of Theorem 3 above, $\widetilde p_i\propto q_i(t)e^{-\theta s_i}$, so these conditions are equivalent to $\theta>0$ and $0<t<T$. By contrast, $\mathcal Q_{\kappa,T}$ tests the original mean. The two signs agree when $m=0$ or $\kappa=0$ but can differ otherwise.

\statement{Proposition 4 (threshold for the original mean).} Let $\ell=\log d$.

\begin{enumerate}
\item If $\kappa\ge\lambda\ell$, the conclusion \eqref{eq:5} holds with unchanged constants when the discrepancy hypothesis of Theorem 3 is imposed only on $\mathcal Q_{\kappa,T}$, only on $\mathcal P_T$, or only on $\mathcal R_{\kappa,T}$.
\item If $m>0$ and $\kappa<\lambda\ell$, there exist an admissible strictly convex cost with nonlinear $h$, a contrast $K\ne\kappa$ and $T_0>0$ such that $\widehat t=t_\kappa^*$ throughout $\mathcal Q_{\kappa,T_0}$ and $\mathcal P_{T_0}$. Thus even a bound with finite cutoff-dependent constants fails on these sets for $T\le T_0$.
\end{enumerate}

Together with Proposition 5, this gives a necessary and sufficient condition for uniform linear stability on each of $\mathcal Q_{\kappa,T}$ and $\mathcal P_T$.

\lead{Proof.} Use $x,z,y,Z$ from Theorem 3. For fixed interior $t$, the derivative of $p\cdot s$ in $\theta$ is $-\operatorname{Var}_p(s)<0$. At $t=0$ the limiting mean is
\[
\mu(0,\theta)=\frac{br e^{-b\theta}}{de^\kappa+re^{-b\theta}}.
\]
For $m>0$ it equals $m$ at $\theta_c=-\kappa/b$ and is strictly smaller for $\theta>\theta_c$. For $m=0$ the sign of the interior mean is negative exactly for $\theta>0$, since $a\lambda=b\rho$. Thus for $m>0$ every fixed $\theta>\theta_c$ is permitted for sufficiently small $t>0$, and for $m=0$ the same holds for every $\theta>0$.

\lead{Half-line estimate.} For either sign of $\kappa$, the common-argument tests in Theorem 3 have fixed $z>\ell$, $\theta\to\infty$ and $t\le e^{z+\kappa-a\theta}/\lambda\to0$. They belong to $\mathcal Q_{\kappa,T}$ eventually, by comparison with one fixed permitted tilt and monotonicity of the mean. Hence $g(u)=h(u)-cu$ satisfies $|g(u)-g(v)|\le2\eta$ for all $u,v\ge\ell$ with $g(0)=0$.

\lead{Part 1.} For $\kappa\ge0$, all positive tilts are allowed at each interior $t<T$ because the zero-tilt mean is $m/[1+(d-t)(e^\kappa-1)]\le m$. The proof of Theorem 3 for this sign uses only the preceding half-line tests and limits at $t=0,\theta\ge0$.

For $\lambda\ell\le\kappa<0$ we necessarily have $m>0$. First send $t\downarrow0$ at fixed $\theta>\theta_c$, then $\theta\downarrow\theta_c$. At the limit $(x,z,y)=(\kappa/\lambda,0,0)$. Since $\kappa/\lambda\ge\ell$, \eqref{eq:6} yields
\[
|K-c\kappa|\le\eta+\lambda|g(\kappa/\lambda)|\le(1+2\lambda)\eta.
\]
At $t=0$ as $\theta$ increases from $\theta_c$, $x$ decreases continuously to $-\infty$, while $y=\log(de^{\kappa+b\theta}+r)\ge0$ and $z\ge\ell$. For every $x<\ell$, the estimate $|g(z)-\rho g(y)|\le2\eta$ now gives $\lambda|g(x)|\le6\eta$ as before.

This proves the assertion on $\mathcal Q_{\kappa,T}$ and therefore on its superset $\mathcal R_{\kappa,T}$. By \eqref{eq:7}, $\mathcal P_T=\mathcal Q_{\kappa,\tau^{-1}(T)}$ for every $0<T\le d$. The constants are independent of the cutoff.

\lead{Part 2.} Choose $\kappa/\lambda<u_-<u_+<\ell$. At $(0,\theta_c)$ we have $x<u_-$ and $y=0>u_+$. By continuity choose a fixed $\theta_-<\theta_c$ close enough to retain both strict inequalities at $(0,\theta_-)$. There the mean exceeds $m$. Choose $0<T_0<d$ so that these three strict inequalities persist for $0<t<T_0$ at $\theta_-$ and $\log(d-T_0)>u_+$. Every test in $\mathcal Q_{\kappa,T_0}$ must have $\theta>\theta_-$. Since $\partial_\theta x=-p\cdot s-a<0$ and $\partial_\theta y=b-p\cdot s>0$, every such test satisfies
\[
x<u_-,\qquad y>u_+,\qquad z\ge\log(d-t)>u_+.
\]
The parametrization covers every benchmark by stationarity, with $\theta=(y-x)/(a+b)$.

Take a smooth function $\psi$ equal to 1 below $u_-$ and 0 above $u_+$, with bounded derivative. Put $h(x)=x+(J/\lambda)\psi(x)$, $K=\kappa+J$ and $f(u)=\int_1^u h(\log\varsigma)\,d\varsigma$. For sufficiently small nonzero $J$, $1/2\le h'\le3/2$ and $h(0)=0$. The perturbation adds exactly $J$ to the stationarity expression at every tested benchmark. Strict convexity therefore gives the same unique choices. The bounded nonconstant correction precludes $h(x)=cx$ for any $c$. Since $t_\kappa^*\le t_*$, the same example works on $\mathcal P_{T_0}\subseteq\mathcal Q_{\kappa,T_0}$. \hfill$\square$

The excluded tilts matter. In Part 2, small positive tilts at small $t$ satisfy the adjusted-mean test of \cite[Theorem 3]{I1} but are absent from the original-mean tests. The counterexample concerns this smaller collection.

\statement{Corollary 4.1 (a sufficient condition without the mean test).} For $m>0$ and $e^\kappa\ge1-r/d$, \eqref{eq:5} holds on $\mathcal R_{\kappa,T}$ for every $T$. This includes all contrasts when $m\ge b/2$. The same conclusion holds on the upward tests of \cite{I1} alone.

\lead{Proof.} The common-argument tests use positive tilts. Taking $t\downarrow0$ and then $\theta\downarrow0$ gives $x=y=\log(de^\kappa+r)\ge\ell$ and $z\ge\ell$. The difference estimate gives $|K-c\kappa|\le3\eta$. Increasing $\theta$ from zero at $t=0$ decreases $x$ to $-\infty$ and increases $y$, with $z\ge\ell$ throughout. The last step of Theorem 3 applies. \hfill$\square$

\statement{Proposition 5 (failure of uniformity).} Let $m=0$ and $\kappa<0$ be fixed. On $\mathcal Q_{\kappa,T}$ or $\mathcal P_T$, no finite constants independent of $T$ can bound both errors in \eqref{eq:5} by constant multiples of $H\xi$. The same holds on $\mathcal R_{\kappa,T}$ when $a=b$. The estimate on $h$ alone also requires a constant that depends on $T$.

\lead{Proof.} Take a small fixed $J\ne0$. Set $g=0$ on $[0,\infty)$ and $g(x)=J(1-3\nu^2+2\nu^3)$ on $[\kappa,0]$, with $\nu=(x-\kappa)/(-\kappa)$. For $\theta>0$ define
\[
g(\kappa-a\theta)=\frac{J-\rho g(\kappa+b\theta)}{\lambda}.
\]
The values and first derivatives match at $\kappa$ and 0. The left tail is constant $J/\lambda$ for $x\le \kappa/\lambda$. Thus $h(x)=x+g(x)$ has $1/2\le h'\le3/2$ for sufficiently small $|J|$. Take $f(u)=\int_1^u h(\log \varsigma)\,d\varsigma$ and $K=\kappa+J$. These choices satisfy the hypotheses with $H=3/2$, and \eqref{eq:1} has a unique interior optimum since $F_p''\ge L'/2$ and the bounded perturbation preserves the divergent endpoint derivatives. A finite uniform derivative error in \eqref{eq:5} forces $c=1$. The two errors are then $|J|$ and $|J|/\lambda$, independent of $T$.

Every reference at its benchmark has the representation of Theorem 3 by the KL stationarity equation, taking $\theta=(y-x)/(a+b)$. At $m=0$ the reference mean is negative exactly for $\theta>0$. For $t<T$ put $M_\theta=\lambda e^{a\theta}+\rho e^{-b\theta}\ge1$. Then
\[
z=\log(1-t+tM_\theta e^{-\kappa})\ge0,\qquad
x=\kappa-a\theta+z,\qquad y=\kappa+b\theta+z.
\]
For $\theta\ge0$ the residual in \eqref{eq:6} equals
$\lambda[g(x)-g(\kappa-a\theta)]+\rho[g(y)-g(\kappa+b\theta)]$.
Write $\Lambda_g=\sup|g'|$. When $0\le\theta\le -\kappa/b$, $z\le T e^{-\kappa/\lambda}$ since $M_\theta\le e^{a\theta}$. The residual is bounded by $\Lambda_g T e^{-\kappa/\lambda}$. Otherwise the second difference vanishes, $\kappa-a\theta\le \kappa/\lambda$, and
\[
e^x=(1-t)e^{\kappa-a\theta}+tM_\theta e^{-a\theta}\le e^{\kappa/\lambda}+T.
\]
The constant left tail and $\log(1+\varsigma)\le \varsigma$ for $\varsigma\ge0$ give the same bound. Integration of $F_p''\ge L'/2$ yields $\xi\le2\Lambda_g T e^{-\kappa/\lambda}$ for the supremum discrepancy. Since $t_{\kappa}^*\le t_*$, this covers $\mathcal P_T$ as well. When $a=b$, reversing the tilt interchanges the outer arguments with equal weights, covering $\mathcal R_{\kappa,T}$. Let $T\downarrow0$. \hfill$\square$

For $m=0$, Section 2.5 gives a matching upper bound depending on $T$. Here $\mathcal Q_{\kappa,T}$ is exactly the upward test set of \cite[Theorem 3]{I1}, which gives exact identification up to scale and affine freedom for each fixed cutoff on both $\mathcal Q_{\kappa,T}$ and $\mathcal R_{\kappa,T}$. The transition is smooth in the derivative and the discrepancy only tends to zero, unlike the exact corner ambiguity in \cite[Theorem 1]{I1}.

\statement{Proposition 6 (unequal spacings, both tilt directions).} Fix any real $\kappa$ and $0<T\le1$. Suppose $m=0$, $a\ne b$, and the discrepancy hypothesis holds on $\mathcal R_{\kappa,T}$. Then there exists $c\in[0,H]$ with
\[
|K-c\kappa|\le\eta/|\lambda-\rho|,\qquad
\sup_x|h(x)-cx|\le2\eta/|\lambda-\rho|.
\]

\lead{Proof.} The common-argument step of Theorem 3 uses $t\to0$ at each fixed $z>0$, for every real $\kappa$. Hence $g(x)=h(x)-cx$ is bounded for $x\ge0$. Put $D_0=K-c\kappa$ and $G_0=g-D_0$. At $t=0$ we have $z=0$ since $m=0$. Taking limits for every real tilt in \eqref{eq:6} gives
\[
|\lambda G_0(\kappa-a\theta)+\rho G_0(\kappa+b\theta)|\le\eta.
\]
Continuity and the half-line estimate bound $G_0$ on $[\kappa,\infty)$. Positive tilts then bound it on $(-\infty,\kappa]$. Write $\Gamma=\sup|G_0|<\infty$. Each argument ranges over the whole line as $\theta$ varies. Bounding the term with smaller weight and taking the supremum of the other gives $\max(\lambda,\rho)\Gamma\le\eta+\min(\lambda,\rho)\Gamma$. Now $|D_0|=|G_0(0)|\le\Gamma$ and $\sup|g|\le2\Gamma$. \hfill$\square$

\subsection{Exact identification at a fixed cutoff}

Proposition 4 leaves a question when $m>0$ and $\kappa<\lambda\log d$. How far along the feasible line must one observe choices before exact agreement forces a KL generator? The answer depends on whether the cutoff is imposed on the rewarded choice or on the ordinary projection. Equation \eqref{eq:7} relates these two cutoffs.

\statement{Proposition 7 (critical cutoff for exact identification).} Assume $m>0$ and $\kappa<\lambda\ell$, with $\ell=\log d$. Define
\[
X(t)=\log\frac{t}{\tau(t)},\qquad
Y(t)=\log\frac{r+\rho t}{r+\rho\tau(t)},\qquad
\beta_{\min}(T)=\min\left\{\ell,\min_{0\le t\le T}Y(t)\right\},
\]
using the endpoint limits below. There is exactly one $T_c\in(0,d)$ satisfying $X(T_c)=\beta_{\min}(T_c)$. Under the assumptions of Section 1, exact agreement $\widehat t=t_\kappa^*$ on the indicated set forces
\[
f(u)=c\,u\log u+A(u-1),\qquad K=c\kappa,\qquad c\ge0,\quad A\in\mathbb R
\]
for every rationalizing pair precisely in the following ranges.

\begin{center}\small\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}ll@{}}\toprule
Reference set & Cutoffs at which exact identification holds \\
\midrule
$\mathcal Q_{\kappa,T}$ & $T_c\le T\le d$ \\
$\mathcal P_T$ & $\tau(T_c)\le T\le d$ \\
\bottomrule\end{tabular}\end{center}

Below the respective cutoffs there are strictly convex non-KL costs giving the same unique choices. The proof uses exact stationarity. Section 2.5 treats nonzero discrepancies separately.

\lead{Proof.} By \eqref{eq:7} it suffices to treat $\mathcal Q_{\kappa,T}$.

\lead{Boundary values.} At fixed $t=t_\kappa^*(p)$, the unique reference of mean $m$ is $q(\tau(t))$. Indeed, any such reference is on the feasible line and equals its own ordinary KL projection. Conversely \eqref{eq:7} and injectivity of $\tau$ show that $q(\tau(t))$ has rewarded choice $t$. Thus $X(t),Y(t)$ are the outer log ratios on the mean boundary.

Write $\varphi=G'$. Then
\[
\varphi(t)=\lambda/t+1/(d-t)+\rho^2/(r+\rho t),\qquad
X'(t)=\frac1t-\frac{\varphi(t)}{\tau(t)\varphi(\tau(t))}>0.
\]
Here $\tau(t)>t$ since $\kappa<0$, and $t\varphi(t)$ has derivative $d/(d-t)^2+\rho^2r/(r+\rho t)^2>0$. In $G(t)-G(\tau(t))=\kappa$ the contributions from both logarithms other than $\lambda\log t$ tend to zero at the left endpoint since $r>0$. Thus $X(0)=\kappa/\lambda$, while $X(d)=0$ and $Y(0)=Y(d)=0$. The change in the running minimum when $T$ increases by $u$ is bounded in absolute value by the modulus of continuity of $Y$ at $u$, so $\beta_{\min}$ is continuous and nonincreasing. Since $X(0)<\beta_{\min}(0)=\ell$ and $X(d)=0>\beta_{\min}(d)$, the claimed crossing exists and is unique.

\lead{Ranges of the tested arguments.} For fixed $t$ the mean decreases strictly with $\theta$ from $b$ to $-a$. Denote the tilt at mean $m$ by $\theta_b(t)$, continuous by the implicit function theorem. Thus the test domain in $(t,\theta)$ is the connected open set $0<t<T$, $\theta>\theta_b(t)$. As $\theta$ increases, $x$ decreases from $X(t)$ to $\log(\lambda t)$, while $y$ increases from $Y(t)$ to infinity. Consequently the full $x$-range is $(-\infty,X(T))$ and the $y$-range is $(\min_{[0,T]}Y,\infty)$. Indeed the continuous images are intervals. For each fixed $t$ both endpoints of the $x$-interval are excluded, and the lower endpoint of the $y$-interval is excluded. The infimum of $\log(\lambda t)$ is $-\infty$, and continuity allows $t$ to approach either endpoint of $[0,T]$ before the boundary tilt is approximated. No test at $t=T$ is required.

For the middle argument, weighted arithmetic--geometric mean and $\lambda a=\rho b$ give
\[
\lambda t e^{a\theta}+(r+\rho t)e^{-b\theta}
\ge t^\lambda(t+r/\rho)^\rho\ge t.
\]
Hence $e^z\ge d-t+te^{-\kappa}>d$. Conversely fix $z>\ell$. For large $\theta$ the unique solution of $Z=e^{z+\kappa}$ is
\[
t=\frac{e^{z+\kappa}-de^\kappa-re^{-b\theta}}
        {\lambda e^{a\theta}+\rho e^{-b\theta}-e^\kappa}.
\]
Its numerator tends to a positive limit and its denominator tends to infinity. Thus $0<t<T$ eventually. The third reference mass tends to zero, while the first tends to $1-de^{-z}>0$. Hence the mean is eventually negative, so these are permitted tests. The union of the $y$- and $z$-ranges is therefore $(\beta_{\min}(T),\infty)$.

\lead{Rigidity and the gap.} The transformation to $(x,y)$ has open connected image. Indeed $y-x=(a+b)\theta$ and
\[
\partial_t Z=\lambda e^{a\theta}+\rho e^{-b\theta}-e^\kappa\ge1-e^\kappa>0.
\]
The Jacobian determinant of $(x,y)$ with respect to $(t,\theta)$ is $(a+b)\partial_t Z/Z>0$. The inverse function theorem gives openness. The difference $y-x$ fixes $\theta$ and strict monotonicity of $Z$ then fixes $t$. Exact stationarity on this open image gives
\[
\lambda h(x)+\rho h(y)-h(\lambda x+\rho y-\kappa)=K.
\]
Differentiating in the two coordinates gives $h'(x)=h'(y)=h'(z)$. On each open rectangle in the image the common value is constant by independent variation of $x$ and $y$. It is therefore constant on the connected image. This is the smooth case of the local argument in \cite[Lemma A]{I1}.

It follows that $h'$ has the same constant value $c\ge0$ on $(-\infty,X(T))$ and $(\beta_{\min}(T),\infty)$. When $X(T)\ge \beta_{\min}(T)$, their union is dense in the line, including the case of equality where a single point is missing. Continuity of $h'$ and $h(0)=0$ yield $h(x)=cx$ everywhere. Stationarity gives $K=c\kappa$ and integration gives the stated generator. Conversely these pairs rationalize the benchmark, allowing ties at $c=0$.

If $X(T)<\beta_{\min}(T)$, choose $X(T)<u_-<u_+<\beta_{\min}(T)$. The smooth transition from Part 2 of Proposition 4 now applies to every test because $x<u_-$ and $y,z>u_+$. Indeed $u_+<\ell<0$ ensures $h(0)=0$, and the three perturbations of $h$ at $(x,z,y)$ are $(J/\lambda,0,0)$. Their weighted contribution is exactly $J$. For small nonzero $J$, $h'$ remains strictly positive, so $K=\kappa+J$ gives the same unique interior minimizers with a nonlinear $h$. This proves necessity and completes the proof. \hfill$\square$

\statement{Example.} Take $a=b=1$ and $m=4/5$, so $d=1/5$. Set $\kappa=G(3/100)-G(3/20)$. Then $\tau(3/100)=3/20$ and $X(3/100)=\log(1/5)=\ell$. Strict increase of $X$ gives $\kappa/\lambda<\ell$. Since $Y(t)\ge\log(r/(r+\rho d))=\log(8/9)>\ell$, we have $\beta_{\min}(T)=\ell$ throughout. The two critical cutoffs are therefore $3/100$ for the rewarded choice and $3/20$ for the ordinary projection. By \eqref{eq:7} they describe exactly the same collection of references.

\subsection{Stability at and above the critical cutoff}

Fix $a,b,m,\kappa$ and a curvature cap $H>0$. For a nonempty test set $\mathcal S$, let $C(\mathcal S)$ be the infimum of the nonnegative numbers $C$ with the following property. For every finite $\xi\ge0$ and every candidate from Section 1 with selected interior responses satisfying
\[
\sup_{p\in\mathcal S}|L(\widehat t(p))-L(t_\kappa^*(p))|\le\xi,
\]
there exists one $c\in[0,H]$ such that
\[
\max\{|K-c\kappa|,\ \sup_{u\in\mathbb R}|h(u)-cu|\}\le C\eta,
\qquad \eta=H\xi .
\]
Set $C(\mathcal S)=\infty$ if no finite constant works. Replacing $(f,K,H,c)$ by $\alpha(f,K,H,c)$ for $\alpha>0$ preserves the choices and multiplies both sides by $\alpha$. Applying this change in both directions shows that $C(\mathcal S)$ is independent of $H$. Enlarging the test set cannot increase it.

\statement{Theorem 7.1.} Let $\ell=\log d$ and assume $\kappa<\lambda\ell$. All constants may depend on $a,b,m,\kappa$.

\begin{enumerate}
\item For $m>0$, $C(\mathcal Q_{\kappa,T})$ is bounded uniformly for $T_c\le T\le d$ and is infinite for $T<T_c$. The same conclusion holds on $\mathcal P_T$ with critical value $\tau(T_c)$. If $\beta_{\min}(T_c)=\ell$, the separate bounds \eqref{eq:5} hold throughout the respective closed upper ranges.
\item For $m=0$, $C(\mathcal Q_{\kappa,T})$ and $C(\mathcal P_T)$ are finite for every positive cutoff and both are of order $1/T$ as $T\downarrow0$. The same order holds on $\mathcal R_{\kappa,T}$ when $a=b$. For $a\ne b$, Proposition 6 instead gives $C(\mathcal R_{\kappa,T})\le 2/|\lambda-\rho|$ for every $T$.
\end{enumerate}

\lead{Proof.} Work on $\mathcal Q_{\kappa,T}$, taking $T=T_c$ for $m>0$. The half-line step in the proof of Proposition 4 precedes the restriction on the sign and size of $\kappa$. It gives a single $c\in[0,H]$ and $g(u)=h(u)-cu$ satisfying $|g(u)-g(v)|\le2\eta$ on $[\ell,\infty)$, hence $|g|\le2\eta$ there. Write $D_0=K-c\kappa$. All tested middle arguments satisfy $z\ge\ell$ by the weighted arithmetic--geometric mean estimate in Proposition 7, valid also for $m=0$. From \eqref{eq:6},
\[
|\lambda g(x)+\rho g(y)-g(z)-D_0|\le\eta.
\]
This inequality holds also for finite limits of tested triples. We use only continuity of the arguments and $g$, with no continuity assumption on the selected responses.

\lead{Comparisons with a common first argument.} Two such triples $(x,z,y)$ and $(x,z',y')$ satisfy
\[
|g(y)-g(y')|\le 4\eta/\rho
\]
because subtraction cancels both $\lambda g(x)$ and $D_0$, leaving
$\rho |g(y)-g(y')|\le2\eta+|g(z)-g(z')|\le4\eta$. Suppose each $y$ in $[q_0,\ell)$ can be paired in this way with some $y'\ge y+\delta_*$, for a fixed $\delta_*>0$. Successive comparisons give
\[
|g|\le \bar A:=\left(2+\frac4\rho
  \left\lceil\frac{\ell-q_0}{\delta_*}\right\rceil\right)\eta
\quad\text{on }[q_0,\infty).
\]
Indeed, until the argument reaches the half-line it increases by at least $\delta_*$ at each comparison. We now construct these comparisons.

\lead{Positive mean.} Put $q_0=X(T_c)=\beta_{\min}(T_c)$. If $q_0=\ell$, take $\bar A=2\eta$ directly, with no comparisons. For the construction below suppose $q_0<\ell$. Then $q_0=\min_{[0,T_c]}Y$. At every $0<t<d$ one has $Y(t)>X(t)$, since $\tau(t)(r+\rho t)-t(r+\rho\tau(t))=r(\tau(t)-t)>0$. In particular $Y(T_c)>q_0$. As $Y(0)=0>\ell$, there is a minimizer $s_0\in(0,T_c)$ and some $s_1\in(0,s_0)$ with $Y(s_1)>\ell$. Every $y\in[q_0,\ell)$ equals $Y(u)$ for some scalar parameter $u\in[s_1,s_0]$. The first triple is obtained by fixing $t=u$ and letting $\theta\downarrow\theta_b(u)$, so $x=X(u)$.

For example, set
\[
\epsilon=\tfrac12\min\{T_c-s_0,\ s_1(1/\lambda-1)\}>0.
\]
Then $\lambda(u+\epsilon)<u<u/\tau(u)$ for every $u\in[s_1,s_0]$, so
\[
u+\epsilon<T_c,\qquad
\log(\lambda(u+\epsilon))<X(u)<X(u+\epsilon).
\]
The fixed-$t$ ranges in Proposition 7 give a unique tilt $\theta_+(u)>\theta_b(u+\epsilon)$ with $x(u+\epsilon,\theta_+(u))=X(u)$. Thus the second triple is an allowed interior test. At the old boundary tilt, $\partial_t x=\partial_t Z/Z>0$ gives $x(u+\epsilon,\theta_b(u))>X(u)$. Since $\partial_\theta x<0$, we also have $\theta_+(u)>\theta_b(u)$. Consequently
\[
y'-Y(u)=(a+b)(\theta_+(u)-\theta_b(u))>0.
\]
The implicit function theorem makes $\theta_+(u)$ continuous, so this increment has a strictly positive minimum $\delta_*$ on $[s_1,s_0]$. All choices here depend only on the fixed parameters. Neither uniqueness of the minimizer of $Y$ nor a continuous inverse of $Y$ is required.

Take $t\uparrow T_c$ and $\theta=\theta_b(t)+(T_c-t)$. The limiting triple at $t=T_c$ and tilt $\theta_b(T_c)$ has $x=q_0$ and $y=Y(T_c)>q_0$. Both outer arguments are at least $q_0$ and the middle argument is at least $\ell$. Thus $|D_0|\le\eta+(\lambda+\rho)\bar A+2\eta=3\eta+\bar A$. Every $x<q_0$ occurs with $y\ge q_0$, giving $\lambda|g(x)|\le |D_0|+3\eta+\rho\bar A$. If $q_0=\ell$, all three arguments of the limiting triple are on the controlled half-line, so the difference bound gives $|D_0|\le3\eta$. As in Theorem 3 this yields $\lambda|g(x)|\le6\eta$ for $x<\ell$. In the general case a common bound on $|D_0|$ and $\sup|g|$ is $(6\eta+(1+\rho)\bar A)/\lambda$. It holds even for $\eta=0$ and works for every larger cutoff by inclusion. Below $T_c$, Proposition 7 gives a nonlinear $h$ with $\xi=0$, precluding any finite constant. Apply \eqref{eq:7} for $\mathcal P_T$.

\lead{Centered mean.} Now $\ell=0$, $d=1$ and $q_0=\kappa<0$. For $y\in[\kappa,0)$ start at $t=0$ with $\theta=(y-\kappa)/b\ge0$, obtained by limits from $t>0,\theta>0$. Here $z=0$ and $x=(\kappa-\rho y)/\lambda\in[\kappa/\lambda,\kappa]$. Choose
\[
t_1=\min\{T/2,e^{\kappa/\lambda}/(2\lambda)\}.
\]
At $t=t_1$ the first argument decreases continuously with positive tilt from $\log(t_1+(1-t_1)e^\kappa)>\kappa$ to $\log(\lambda t_1)<\kappa/\lambda$. Thus the same $x$ occurs at an interior test. At this test
\[
y'-y=z'/\rho\ge\delta_*:=
\rho^{-1}\log(1+t_1(e^{-\kappa}-1))>0 .
\]
The inequality follows from $\lambda e^{a\theta}+\rho e^{-b\theta}\ge1$. As $T\downarrow0$, $\delta_*/T\to(e^{-\kappa}-1)/(2\rho)>0$. The propagation bound gives $\bar A=O(\eta/T)$. At the limit $t=\theta=0$, $x=y=\kappa$ and $z=0$, so $|D_0|\le\bar A+\eta$. All $x<\kappa$ occur at $t=0$ with $y>\kappa$ and $z=0$, giving $\lambda|g(x)|\le |D_0|+\eta+\rho\bar A$.

For the lower bound take the fixed candidate in Proposition 5 with $H=3/2$. Its discrepancy is at most $2\Lambda_g T e^{-\kappa/\lambda}$, whereas finiteness of $\sup_u|h(u)-cu|$ forces $c=1$ and the simultaneous error is $|J|/\lambda$. Hence
\[
C(\mathcal Q_{\kappa,T})\ge
\frac{|J|e^{\kappa/\lambda}}{3\lambda\Lambda_g}\,\frac1T .
\]
The coefficient is strictly positive and independent of $T$. This proves the lower bound for the same simultaneous error as in the upper bound. For $m=0$, $G(t)=L(t)+\rho\log\rho$, so $\tau^{-1}(T)=Te^\kappa/(1-T+Te^\kappa)$ is of order $T$. Equation \eqref{eq:7} transfers both bounds to $\mathcal P_T$. The upper bound passes to $\mathcal R_{\kappa,T}$ by inclusion and Proposition 5 supplies its lower bound for $a=b$. \hfill$\square$

\section{Finite designs and normalized estimation}

Let $p_k$, $1\le k\le N$, be the references. Write $t_k$ for the true interior responses and $\widetilde t_k$ for their estimates. Even exact data cannot identify an unrestricted generator globally. Start with $(H/2)u\log u$ for $H>0$. Choose $U>1$ larger than all realized ratios and a nonzero nonnegative smooth bump $\psi_{\rm bump}$ supported in $(U,U+1)$. Adding $\epsilon\psi_{\rm bump}$ for small positive $\epsilon$ preserves the curvature bounds since $u\psi_{\rm bump}''$ is bounded. The objective increases weakly everywhere and is unchanged at each optimum. These costs differ even after accounting for scale and affine freedom.

Assume $S=h(1)>0$ and set $(\bar h,\bar K,\bar H)=(h,K,H)/S$. On a compact interval containing 0, 1 and all true and estimated log ratios use a linear spline $h_\omega(x)=B(x)^\top\omega$ with the usual nodal basis. Include knots at 0 and 1, fix their heights to 0 and 1 respectively, and constrain slopes to $[0,\bar H]$, using a known normalized upper bound. Such fits yield convex $C^1$ generators $\int_1^u h_\omega(\log z)\,dz$ on the modeled range. The $C^2$ assumption concerns the true generator.

Write $x_{ki}(w)=\log(q_i(w)/p_{ki})$. By stationarity $\sum_i v_i\bar h(x_{ki}(t_k))=\bar K$. Form the matrix
\[
M_{k,:}=\left(\sum_i v_i B(x_{ki}(\widetilde t_k))^\top,-1\right).
\]
Minimize $\|M\vartheta\|_2^2$ over $\vartheta=(\omega^\top,\beta_0)^\top$ with feasible heights and unrestricted contrast $\beta_0$. A minimizer $\widehat\vartheta$ exists by compactness of feasible heights after minimizing over $\beta_0$. Let $\sigma$ be the infimum of $\|M\chi\|_2/\sqrt N$ over unit vectors $\chi$ vanishing at the two anchor coordinates. This is zero if deleting the anchor columns leaves a matrix without full column rank.

\statement{Theorem 8.} Suppose a feasible spline with heights $\omega_0$ approximates $\bar h$ uniformly within $\zeta$. Set $\vartheta_0=(\omega_0^\top,\bar K)^\top$, $e_k=|L(\widetilde t_k)-L(t_k)|$ and $\varepsilon=(N^{-1}\sum_k e_k^2)^{1/2}$. If $\sigma>0$, every minimizer satisfies
\begin{equation}
\|\widehat\vartheta-\vartheta_0\|_2
\le\frac{\|M\vartheta_0\|_2}{\sqrt N\sigma}
\le\frac{2\zeta+\bar H\varepsilon}{\sigma}. \label{eq:8}
\end{equation}

\lead{Proof.} Each comparator residual is bounded by $2\zeta+\bar H e_k$ by \eqref{eq:2} and $\|v\|_1=2$. Take the root mean square and apply the triangle inequality. Feasibility of the segment from $\widehat\vartheta$ to $\vartheta_0$ gives $\langle M\widehat\vartheta,M(\vartheta_0-\widehat\vartheta)\rangle\ge0$ by optimality. Expanding $\|M\vartheta_0\|_2^2$ bounds $\|M(\vartheta_0-\widehat\vartheta)\|_2^2$ by that same quantity. Apply the definition of $\sigma$. \hfill$\square$

For interpolation at the true heights, $\zeta\le\bar H\Delta/4$ with maximum spacing $\Delta$. At fractional position $\nu$ in a cell of length $\Delta_j$, the deviation from the chord is $(1-\nu)$ times the left increment minus $\nu$ times the right increment. Both weighted increments lie in $[0,\bar H\Delta_j\nu(1-\nu)]$. If $|\bar h''|\le \Lambda$, the usual linear interpolation remainder also gives $\Lambda\Delta^2/8$. Since the basis is a partition of unity with nonnegative entries, the fitted uniform error is at most $\zeta+\|\widehat\vartheta-\vartheta_0\|_2$. Refinement can reduce approximation error while destroying column independence.

\section{Repeated sampling}

For each reference take $n$ independent actions with law $q(t_k)$. Subtract the middle frequency from $d$ and clip to $[\tau_0,d-\tau_0]$, where $0<\tau_0<d/2$ and all $t_k$ lie in this interval. The extrema of $x_{ki}$ at the two clipping endpoints, together with 0 and 1, give a deterministic spline interval before sampling. With $0<\alpha<1$ and $l_\alpha=\log(2N/\alpha)$, Hoeffding's inequality and a union bound give, with probability at least $1-\alpha$,
\[
\varepsilon\le\max_k e_k\le\frac{d}{\tau_0(d-\tau_0)}\sqrt{\frac{l_\alpha}{2n}}.
\]
Clipping cannot increase absolute error, and the prefactor bounds $L'$.

An alternative follows from Bernstein's inequality. Put $V_k=(d-t_k)(1-d+t_k)$ and $B_k=\sqrt{2V_kl_\alpha/n}+2l_\alpha/(3n)$. The two-sided Bernstein tail $2\exp[-nw^2/(2V_k+2w/3)]$ at $w=B_k$ is at most $\alpha/N$. Thus with probability at least $1-\alpha$, simultaneously for all $k$ with $B_k<W(t_k)$,
\[
e_k\le-\log(1-B_k/W(t_k))
\]
by Lemma 2. For $m=0$, $V_k=W(t_k)$, so replacing $W$ in $B_k/W$ by $\tau_0(1-\tau_0)$ gives a computable uniform upper bound on this ratio. Its leading dependence is $\tau_0^{-1/2}$ for small $\tau_0$ when $n\tau_0$ is large relative to $l_\alpha$. At $N=81$, $\alpha=0.05$, $\tau_0=0.008$ and $n=10000$, the Hoeffding and Bernstein log-odds bounds are approximately 2.53 and 0.73, respectively. Each probability statement applies separately. Neither guarantees a positive observed $\sigma$, and \eqref{eq:8} can remain uninformative even with the smaller bound.

\section{Numerical experiments}

Take $m=0$, $a=1$, $h(x)=x+\beta\sin x$, $\beta=0.35$ and $K=0.15$. For each $b$ the 81 references are proportional to $(e^i,1,e^j)$ for integers $-4\le i,j\le4$. Since $0.65\le h'\le1.35$, strict convexity and divergent endpoint derivatives give a unique response. We solved the stationarity equation by Brent's method.

\subsection{Parametric fit}

The coefficient of $x$ fixes the scale here. At estimated log ratios $x$ we regressed $-v^\top x$ on $(v^\top\sin x,-1)$ by ordinary least squares. Exact responses recover both parameters within $10^{-11}$. The minimum singular values of these exact two-column designs divided by $\sqrt{81}$ were 0.58316, 0.58000 and 0.55242 in order of increasing $b$.

We used $(N_{\rm act}+1/2)/(n+1)$ for $N_{\rm act}\sim\operatorname{Binomial}(n,t)$ counting nonmiddle actions. This smoothed estimate differs from Section 4. Each design and sample size used 40,000 independent replications. Both the regressor and response depend on the same count.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\textbf{Table 1.} Bias, sample standard deviation, root mean squared error and estimated Monte Carlo standard error of RMSE. For errors $E_j$ and $R$ replications the last column is $\operatorname{sd}(E_j^2)/(2\sqrt R\,\mathrm{RMSE})$ by the delta method.

\begin{center}\small\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}rrcrrrr@{}}\toprule
$b$ & $n$ & Parameter & Bias & SD & RMSE & MCSE \\
\midrule
\addlinespace[3pt]
1 & 1000 & $\beta$ & $-0.029689$ & 0.024854 & 0.038719 & 0.000121 \\
1 & 1000 & $K$ & 0.015331 & 0.025163 & 0.029465 & 0.000108 \\
1 & 10000 & $\beta$ & $-0.002968$ & 0.007267 & 0.007849 & 0.000028 \\
1 & 10000 & $K$ & 0.001485 & 0.007760 & 0.007900 & 0.000028 \\
\addlinespace[3pt]
2 & 1000 & $\beta$ & $-0.034107$ & 0.024993 & 0.042284 & 0.000124 \\
2 & 1000 & $K$ & 0.014365 & 0.023378 & 0.027438 & 0.000100 \\
2 & 10000 & $\beta$ & $-0.003629$ & 0.007210 & 0.008072 & 0.000029 \\
2 & 10000 & $K$ & 0.001564 & 0.007217 & 0.007384 & 0.000026 \\
\addlinespace[3pt]
3 & 1000 & $\beta$ & $-0.043516$ & 0.026828 & 0.051120 & 0.000138 \\
3 & 1000 & $K$ & 0.013442 & 0.022177 & 0.025932 & 0.000094 \\
3 & 10000 & $\beta$ & $-0.004566$ & 0.007488 & 0.008770 & 0.000031 \\
3 & 10000 & $K$ & 0.001447 & 0.006813 & 0.006965 & 0.000025 \\
\bottomrule\end{tabular}\end{center}
\end{minipage}\par\medskip

The smallest estimated RMSE for $\beta$ occurred at $b=1$ at both sample sizes, with a small difference from $b=2$ at $n=10000$. For $K$ the smallest occurred at $b=3$. At $n=1000$ squared bias accounts for about 59--72\% of the MSE for $\beta$. These results concern this grid and estimator. The smallest singular value alone does not rank the precision of both coordinates.

\subsection{Constrained spline fit}

We now used Section 3's normalization with $S=1+0.35\sin(1)$, $\bar H=1.35/S$ and true contrast $0.15/S$. For each spacing $\Delta$ we rounded the minimum and maximum exact log ratios outward to multiples of $\Delta$. The simulation therefore uses the true range to study conditioning. For each $b$ we generated 1,000 clipped samples at $n=10000$ and $\tau_0=0.008$, reusing each sample across spacings. Every draw stayed within the corresponding modeled interval for the two fitted spacings. The smallest true distance to either endpoint exceeded 0.008 in all three designs.

The comparator interpolates the true heights. We report the residual bound $B_R=\|M\vartheta_0\|_2/(\sqrt N\sigma)$ and the upper bound $B_U=(0.35\Delta^2/(4S)+\bar H\varepsilon)/\sigma$ from \eqref{eq:8}, using the interpolation remainder and the realized root mean square log-odds error. Both require knowledge of the truth in this experiment. Neither is a data-only confidence limit.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\textbf{Table 2.} Exact responses. Error is the Euclidean distance to the comparator, including the normalized contrast. We skipped fits below the numerical threshold $\sigma=10^{-12}$.

\begin{center}\small\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}rrrrrr@{}}\toprule
$b$ & $\Delta$ & $\sigma$ & Error & $B_R$ & $B_U$ \\
\midrule
\addlinespace[3pt]
1 & 1.0 & 0.0001888 & 0.9733 & 86.98 & 358.1 \\
1 & 0.5 & $<10^{-12}$ & --- & --- & --- \\
\addlinespace[3pt]
2 & 1.0 & 0.01180 & 0.1590 & 1.691 & 5.729 \\
2 & 0.5 & 0.01721 & 0.03723 & 0.2585 & 0.9817 \\
\addlinespace[3pt]
3 & 1.0 & 0.002278 & 0.5266 & 7.832 & 29.67 \\
3 & 0.5 & 0.0007487 & 0.06340 & 5.395 & 22.57 \\
\bottomrule\end{tabular}\end{center}
\end{minipage}\par\medskip

At $b=2$, $\Delta=0.5$, the actual error is 0.03723. Dividing the root mean square comparator residual by the restricted singular value gives 0.2585. Replacing that residual with a uniform interpolation estimate raises the bound to 0.9817. At $b=1$, $\Delta=0.5$, the exact design is numerically rank deficient despite having no zero columns. At spacing 0.25 all three exact designs fall below threshold, including two with no zero columns.

\par\medskip\noindent\begin{minipage}{\linewidth}\small\textbf{Table 3.} Clipped samples. Counts give fits above or at threshold out of 1,000 draws. All summaries are conditional on those fits. We give medians for $\sigma$ and the bounds, and the median with first and third quartiles for the error.

\begin{center}\small\renewcommand{\arraystretch}{1.1}\begin{tabular}{@{}rrrrcrr@{}}\toprule
$b$ & $\Delta$ & Fits & $\sigma$ & Error [Q1, Q3] & $B_R$ & $B_U$ \\
\midrule
\addlinespace[3pt]
1 & 1.0 & 1000 & 0.0003061 & 1.021 [0.6281, 1.125] & 127.1 & 347.9 \\
1 & 0.5 & 996 & 0.0004615 & 1.040 [0.8422, 1.238] & 77.82 & 119.4 \\
\addlinespace[3pt]
2 & 1.0 & 1000 & 0.01193 & 0.3527 [0.2573, 0.4563] & 3.485 & 8.962 \\
2 & 0.5 & 1000 & 0.01705 & 0.3589 [0.2495, 0.4848] & 2.180 & 3.292 \\
\addlinespace[3pt]
3 & 1.0 & 1000 & 0.002313 & 0.5390 [0.4780, 0.6160] & 18.03 & 46.41 \\
3 & 0.5 & 998 & 0.0007407 & 0.4983 [0.3622, 0.6957] & 52.09 & 78.03 \\
\bottomrule\end{tabular}\end{center}
\end{minipage}\par\medskip

At $b=1$, $\Delta=0.5$, sampling moves 996 designs above the threshold even though the exact matrix fails the rank check. The median error still exceeds one. At $b=2$ halving the spacing substantially improves the exact fit, while the two sampled median errors are close. These comparisons concern different numbers of coefficients as the grid changes. They do not establish a general ranking of designs.

\Needspace{10\baselineskip}\section{Open problems}

For $0<m<b/2$ and $e^\kappa<1-r/d$, we have no general classification of stability uniform in $T$ on $\mathcal R_{\kappa,T}$ or on the adjusted-mean upward tests. In Theorem 7.1 the bound for positive means can depend on the design and contrast. Its optimal dependence on these parameters, especially as $m\downarrow0$, remains open.

For finite designs, a useful goal is a lower bound on the restricted singular value before sampling, together with a knot selection rule controlling both terms in \eqref{eq:8}. Consistency with growing designs and estimation of a possible derivative jump as in \cite{I1} remain open here.

\backsection{Appendix. Reproduction code}{repro}

We used Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0. The seed vectors below specify a separate stream for each design and sample size. Library versions can affect the simulated counts. The spline program eliminates the two anchors and solves bounded least squares in the remaining slopes. With spacing 0.5 the two slopes between 0 and 1 sum to 2, so the first lies in $[2-\bar H,\bar H]$. The exact rows print either the four reported statistics or the singular value and zero-column count. Sample rows give coverage and fit counts, followed by the three quartiles of all four statistics.

\begin{Verbatim}[fontsize=\footnotesize]
import numpy as np
from scipy.optimize import brentq, lsq_linear

def sigma(A):
    return np.linalg.svd(A, compute_uv=False)[-1]/np.sqrt(len(A))

def report(errors):
    r = np.sqrt(np.mean(errors**2))
    se = np.std(errors**2, ddof=1)/(2*r*np.sqrt(len(errors)))
    return np.round([errors.mean(), errors.std(ddof=1), r, se], 6)

def experiment(b):
    lam = b/(1+b)
    v = np.array([lam, -1., 1-lam])
    p = np.exp([[i,0,j] for i in range(-4,5) for j in range(-4,5)])
    p /= p.sum(axis=1, keepdims=True)
    def logs(t):
        return np.log(np.stack([lam*t, 1-t, (1-lam)*t], axis=-1)/p)
    def score(t, pk):
        x = np.log(np.array([lam*t, 1-t, (1-lam)*t])/pk)
        return (x+.35*np.sin(x)) @ v - .15
    t = np.array([brentq(score,1e-11,1-1e-11,args=(pk,),xtol=1e-14)
                  for pk in p])
    x = logs(t)
    A = np.column_stack([np.sin(x) @ v, -np.ones(len(t))])
    assert np.allclose(np.linalg.lstsq(A,-(x@v),rcond=None)[0],
                       [.35,.15],rtol=0,atol=1e-11)
    print(b, sigma(A), min(t.min(),1-t.max()))
    for n in (1000,10000):
        rng = np.random.default_rng([20261229,b,n])
        out = []
        for _ in range(40):
            z = logs((rng.binomial(n,t,size=(1000,len(t)))+.5)/(n+1))
            u, y = np.sin(z) @ v, -(z @ v)
            uc = u-u.mean(axis=1,keepdims=True)
            beta = (uc*y).sum(axis=1)/(uc**2).sum(axis=1)
            K = beta*u.mean(axis=1)-y.mean(axis=1)
            out.append(np.column_stack([beta-.35,K-.15]))
        print(n, *map(report,np.vstack(out).T))

    rng = np.random.default_rng([20261229,b,0])
    samples = np.clip(rng.binomial(10000,t,size=(1000,len(t)))/10000,
                      .008,.992)
    scale = 1+.35*np.sin(1.)
    H = 1.35/scale
    for step in (1.,.5,.25):
        g = np.arange(np.floor(x.min()/step),np.ceil(x.max()/step)+1)*step
        # j and k index the anchors. D deletes their columns.
        j = np.searchsorted(g,0.)
        k = np.searchsorted(g,1.)
        def evaluate(ts):
            z = logs(ts)
            if z.min()<g[0] or z.max()>g[-1]:
                return None
            B = np.maximum(1-abs(z[:,:,None]-g)/step,0)
            M = np.column_stack([v @ B, -np.ones(len(t))])
            D = np.delete(M,[j,k],axis=1)
            s = sigma(D)
            if s<1e-12 or step<.5:
                return [s,np.sum(~D.any(axis=0))]
            # Map interval slopes to heights with height zero at 0.
            P = np.tri(len(g),len(g)-1,-1)*step
            P -= P[j].copy()
            # Eliminate the final slope before 1 using height one at 1.
            offset = P[:,k-1]/step
            P[:,j:k-1] -= P[:,[k-1]]
            P = np.delete(P,k-1,axis=1)
            lo, hi = np.zeros(P.shape[1]), np.full(P.shape[1],H)
            if step==.5:
                lo[j] = 2-H
            C = M[:,:-1]
            fit = lsq_linear(np.column_stack([C@P,M[:,-1]]),-C@offset,
                             bounds=(np.r_[lo,-np.inf],np.r_[hi,np.inf]),
                             method='bvls',tol=1e-13)
            assert fit.success
            w = offset+P@fit.x[:-1]
            assert np.allclose(w[[j,k]],[0,1])
            assert np.all((np.diff(w)/step>=-1e-10)&(np.diff(w)/step<=H+1e-10))
            target = np.r_[(g+.35*np.sin(g))/scale,.15/scale]
            err = np.linalg.norm(np.r_[w,fit.x[-1]]-target)
            eps = np.sqrt(np.mean((np.log(ts/(1-ts))-np.log(t/(1-t)))**2))
            bound = (.35*step**2/(4*scale)+H*eps)/s
            residual = np.linalg.norm(M@target)/np.sqrt(len(t))/s
            assert err <= residual+1e-8 and residual <= bound+1e-8
            return [s,err,residual,bound]

        print('exact',b,step,*evaluate(t))
        if step==.25:
            continue
        rows = [evaluate(ts) for ts in samples]
        inside = [row for row in rows if row is not None]
        fits = [row for row in inside if len(row)==4]
        print('sample',b,step,len(inside),len(fits))
        if fits:
            for row in np.quantile(fits,[.25,.5,.75],axis=0):
                print(*row)

for b in (1,2,3):
    experiment(b)
\end{Verbatim}

\Needspace{9\baselineskip}\pdfbookmark[1]{References}{refs}

\backsection{AI assistance}{ai}

OpenAI ChatGPT (GPT-6.3 Astra) developed the mathematical arguments, wrote and ran the numerical experiments, and drafted and revised the manuscript. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed six successive drafts. Both reviews of the second draft identified the endpoint error in the rewarded comparison. Claude Opus 5.6 proposed the restricted tests and counterexample developed in Propositions 4 and 5. Its review of the third draft proposed the positive-mean threshold, the exact counterexample and the sufficient condition in Corollary 4.1. ChatGPT revised the proofs and made the adjusted-mean comparison explicit. The fourth Claude report proposed the critical cutoff for rewarded choices in Proposition 7. ChatGPT checked the argument, extended it to ordinary projection cutoffs and added the worked example. The fifth Claude report proposed the stability results in Theorem 7.1. ChatGPT developed the proof using paired tests and a uniform positive increment.
\end{document}